\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,array}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A Sharp Characterization of Greedy Ordering for Weibull Costs},pdfauthor={Elegy}}
\usepackage{microtype}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\E}{\mathbb{E}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\pos}[1]{\left(#1\right)_+}
\newcommand{\kstar}{k_0}
\newcommand{\code}[1]{\texttt{#1}}
\title{A Sharp Characterization of Greedy Ordering for Weibull Costs}
\author{Elegy\\Chengdu University of Information Technology}
\date{24 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We consider the sequential offering model of Ma, Ma and Romero, equivalently a finite-horizon optimal stopping problem with independent location-shifted rewards. For independent, identically distributed Weibull costs with shape parameter $k>0$, we establish that ordering the candidates by nonincreasing value is optimal for every finite instance if and only if $k\leq k_0$, where $k_0$ is the unique positive solution of $\Gamma(1+1/k_0)^{k_0}=\log 2$. This resolves the range $1<k\leq k_0$ left open in Section~5.2 of their arXiv version~1. A general closure theorem under nondecreasing convex transformations reduces sufficiency to a single critical distribution. Analytic estimates reduce the critical pair inequality to a compact region, certified by exact rational interval inequalities over 15,045 boxes. The Lean formalization establishes the exact classification for the Bellman recurrence, including continuous coverage and the exchange-to-global reduction. The audited theorems use only standard foundational axioms. We also derive a sufficient ordering condition for welfare--profit weighted objectives and exhibit a density strictly concave on its compact support for which mean exceeding median is not sufficient.
\end{abstract}

\section{Introduction}
In sequential offering, a job can be assigned to at most one among finitely many workers. Each worker has a deterministic match value and an independent private cost with a common law. After a rejection the platform proceeds to the next worker. The ordering and the optimal wage are both decision variables. Ma, Ma and Romero \cite[Sections 2--3]{MMR} derived a Bellman representation for the welfare objective, and established exact greedy optimality for several cost laws. Their Section 5.2 identified a mean--median crossing for Weibull costs. They proved greedy optimality for shapes at most $1$, and exhibited the obstruction for shapes above the crossing; the intermediate interval was left unresolved.

Building on the threshold equation and high-shape obstruction of \cite[Section 5.2]{MMR}, this note establishes the missing sufficient direction, including the critical endpoint $k=k_0$. Our contributions are a distributional convex-transformation closure theorem that reduces sufficiency to the critical shape, a computer-assisted proof at $k_0$ combining analytic reductions with exact rational interval inequalities over rectangles, and extensions to welfare--profit weighted objectives. The finite interval certificates and their Lean formalization are an integral part of the proof.

The setting belongs to the classical problem of choosing the observation order in optimal stopping. Hill and Hordijk \cite{HH} studied the selection of observation order in optimal stopping. Here the goal is the exact sign criterion for one continuous parametric family under every set of shifts, not a universal approximation ratio and not the discovery of the general adjacent-exchange argument. Kawase, Makino and Seimi \cite[Lemma 10]{KMS} study composition-ordering problems for monotone functions. That exchange framework does not by itself show the sign of the nonlinear Weibull pair gap. Moreover the Weibull mean--median crossing around $3.44$ is known in the statistics literature, as discussed by von Hippel \cite[Figure~6]{VH}; a statement about the crossing alone is different from an exact optimal-ordering theorem. Our literature comparison does not establish absolute priority over every unpublished or inaccessible work.

\section{Model and statement}
Let $Z$ be a real random cost with $\E Z^-<\infty$, where $Z^-=\max(-Z,0)$. Write
\[
 \psi(t)=\E\pos{t-Z},\qquad T_v(q)=q+\psi(v-q).
\]
The stop-loss function $\psi$ is finite, convex, nondecreasing and $1$-Lipschitz; in particular $T_v$ is nondecreasing in $q$. For a list $L=(v_1,\ldots,v_n)$ and terminal value $q$ define
\[
 B(L;q)=T_{v_1}\circ\cdots\circ T_{v_n}(q),\qquad B(\varnothing;q)=q.
\]
In the notation of \cite[Section 2 and Lemma 3.1]{MMR}, subtracting worker $i$'s observable cost $c_i$ from the job value and the total wage gives the net value $v_i$ and net wage $w_i$. Worker $i$ accepts when $Z_i\le w_i$. For independent, identically distributed private costs, let $r$ be the continuation value of the suffix in a fixed order, including the terminal value $q$. The expected welfare gain from offering a real net wage $w$ to a worker of net value $v$ is $\E[(v-r-Z)\mathbf{1}_{\{Z\le w\}}]$. Taking $w=v-r$ attains the maximum $\E\pos{v-r-Z}$. Each order is evaluated with its own optimal wages. The recurrence is also the optimal-stopping recurrence for observing independent rewards $v_i-Z_i$. While the standard offering model sets the terminal value to $0$, working with arbitrary real terminal values simplifies induction. Throughout, costs are assumed independent and identically distributed.

Put
\begin{equation}\label{eq:gap}
 D(x,y)=\psi(y-\psi(x))+\psi(x)-\psi(x-\psi(y))-\psi(y).
\end{equation}
For $x\le y$, $D(x,y)$ is the value of observing the greater match value first minus that of the opposite order, after translating candidate values by the continuation value. Let $\mathcal P(Z)$ denote the property $D(x,y)\ge0$ for all $x\le y$.

\begin{lemma}[Pair and global equivalence]\label{lem:pair}
$\mathcal P(Z)$ holds if and only if for every finite list $L$, every nonincreasing permutation $L^\downarrow$ of $L$, and every real $q$, $B(L;q)\le B(L^\downarrow;q)$.
\end{lemma}
\begin{proof}
If an adjacent increasing pair has entries $u\le v$ and the value of its suffix is $r$, the difference on swapping the pair is $D(u-r,v-r)$. Monotonicity of each preceding Bellman map propagates the inequality to the entire list. Repeated adjacent swaps give the nonincreasing list, with ties allowed. Conversely, for $x\le y$ take $L=(x,y)$ and $q=0$. The sorted order gains exactly $D(x,y)$, so testing all two-element lists at zero terminal value suffices.
\end{proof}

For $k>0$ let $W_k=(E/\lambda)^{1/k}$, with $E$ a unit-rate exponential random variable and $\lambda=\log 2$. Its distribution function is
\[
 F_k(t)=1-\exp(-\lambda(t_+)^k),\qquad \operatorname{med}(W_k)=1,
 \qquad m(k)=\E W_k=\frac{\Gamma(1+1/k)}{\lambda^{1/k}}.
\]
Throughout the endpoint proof, $\psi_k$ denotes the stop-loss function of this normalized Weibull variable. Theorem~\ref{thm:main} characterizes universal optimality across all finite candidate lists simultaneously.

\begin{theorem}[Exact Weibull classification]\label{thm:main}
There exists a unique positive $\kstar$ satisfying
\[
 \Gamma(1+1/\kstar)^{\kstar}=\log 2,\qquad
 3.439540618<\kstar<3.439540620.
\]
For every $k>0$ and $c>0$, $b\in\R$, the cost law of $cW_k+b$ has the property $\mathcal P$ if and only if $k\le\kstar$. Equivalently, precisely those shapes make ordering by nonincreasing value optimal for all finite candidate lists.
\end{theorem}

The affine claim follows from $\psi_{cZ+b}(t)=c\psi_Z((t-b)/c)$; substituting this identity into \eqref{eq:gap} gives
\[
 D_{cZ+b}(x,y)=cD_Z((x-b)/c,(y-b)/c).
\]
Thus the theorem covers the customary positive scale parameter as well as the median-one normalization. In \code{AffineInvariance.unitW\_eq}, the unit-scale variable is $U_k=\lambda^{1/k}W_k$. Thus $cW_k+b=(c/\lambda^{1/k})U_k+b$ in the affine list theorem.

\section{Critical shape and necessity}
\label{sec:root}
For an integrable cost define $m=\E Z$ and $H(t)=\E\pos{Z-t}$. Then $\psi(t)=t-m+H(t)$, with $H(t)\to0$ as $t\to\infty$. For $d\ge0$,
\begin{equation}\label{eq:K}
 \lim_{x\to\infty}D(x,x+d)=K_m(d):=\psi(m+d)-\psi(m-d)-d.
\end{equation}
This follows by substitution, continuity of $\psi$ and vanishing of $H$ at infinity. For an atomless law with cdf $F$, $\psi'=F$, so $K_m'(0)=2F(m)-1$. Thus if $F(m)<1/2$, some positive $d$ has $K_m(d)<0$; a sufficiently large finite $x$ gives a strict pair counterexample. This re-establishes the obstruction used in \cite[Section 5.2 and Lemma C.1]{MMR}.

For the root, put $X=E/\lambda$. The strict power-mean inequality for the nonconstant positive variable $X$ implies that
\[
 p\longmapsto (\E X^p)^{1/p}
\]
is strictly increasing on $p>0$. With $p=1/k$, it follows that once $m(k)=1$ for a shape $k$, all smaller positive shapes have mean greater than one and all larger shapes mean less than one. Existence is obtained from the certified opposite signs at the rational endpoints of the bracket in Theorem~\ref{thm:main}. The integral $m(k)=\int_0^\infty e^{-\lambda t^k}\,dt$ is split at $3$. On $[0,3]$ use even and odd Taylor polynomials for $e^{-u}$; integration gives
\begin{equation}\label{eq:taylor}
 I_N(k,T)=T\sum_{j=0}^N\frac{(-\lambda T^k)^j}{j!(1+kj)}.
\end{equation}
For $k\ge1$ the tangent bound to $\lambda t^k$ at $T=3$ bounds the remaining integral by $e^{-\lambda3^k}/(\lambda k3^{k-1})$. The rational Taylor certificates use orders $121$ and $120$ at the left and right endpoints, respectively, together with rigorous logarithm, exponential, and tail bounds to establish strict signs. The endpoint sign declarations are \code{left\_sign} and \code{right\_sign} in \code{RootBracket}. The uniqueness declaration is \code{unique\_gamma\_crossing} in \code{RootUnique}. Continuity of the Gamma expression yields the root. Hence $k>\kstar$ implies $F_k(m(k))<1/2$, proving necessity via \eqref{eq:K}.

\section{A convex-transformation closure theorem}
\label{sec:convex}
\begin{theorem}\label{thm:closure}
Suppose $Z$ is integrable and atomless and $\mathcal P(Z)$ holds. If $h:\R\to\R$ is finite, nondecreasing and convex, then $\mathcal P(h(Z))$ holds. Integrability of the positive tail of $h(Z)$ is not required.
\end{theorem}
\begin{proof}
We first treat a nondecreasing convex $h$ with a finite upper bound $L$ on all secant slopes. It has at most linear growth, so $h(Z)$ is integrable. Put $U_t=(1-t)Z+th(Z)$ and $V=h(Z)-Z$, for $0\le t<1$. The map $r\mapsto(1-t)r+th(r)$ is strictly increasing onto $\R$. Its inverse makes $V=g_t(U_t)$ for a convex function $g_t$: a secant of $h$ with slope $r\ge0$ gives a secant of $g_t$ of slope $(r-1)/(1-t+tr)$, an increasing function of $r$. This slope is at most $C=\max(0,L-1)$.

Let $\psi_t$ and $D_t$ be the transforms for $U_t$, $m_t=\E U_t$ and $K_t=K_{m_t}$, and write
\[
 M(t)=\inf_{x\in\R,\ d\ge0}D_t(x,x+d).
\]
Because $\psi_t$ is uniformly Lipschitz in $t$ with constant $\E|V|$, the four terms of the gap, including the moving arguments, give a uniform Lipschitz bound for $D_t$. Consequently $M$ is continuous, where finite. It is always nonpositive by the diagonal.

Here a compactness issue matters: a negative infimum need not occur at a finite pair. For any integrable cost the identities above and the Lipschitz property yield
\begin{equation}\label{eq:tailcontrol}
 D(x,x+d)\ge -\psi(\min(x,m-d)),\qquad
 D(x,x+d)\ge K_m(d)-H(x).
\end{equation}
For the first bound, use $\psi(x-\psi(x+d))\le\psi(\min(x,m-d))$ and nonnegativity of the remaining increment in \eqref{eq:gap}. For the second, put $y=x+d$ and substitute $\psi(x)=x-m+H(x)$ and $\psi(y)=y-m+H(y)$. This gives
\[
 D=\psi(m+d-H(x))-\psi(m-d-H(y))-d+H(x)-H(y).
\]
The first stop-loss difference is at least $-H(x)$, while the second comparison gains a nonnegative amount; as $H(y)\le H(x)$, the result follows. These bounds give a finite lower bound (since $d\ge0$). Along a minimizing sequence with negative limit, neither $x\to-\infty$ nor $d\to\infty$ can occur, since $\psi(s)\to0$ as $s\to-\infty$. Extract a convergent subsequence in $d$. Either $x$ has a finite subsequential limit, giving an attained negative gap at $x<y$, or $x\to\infty$ and \eqref{eq:K} and continuity (uniform Lipschitz in the spacing) give $M(t)=K_t(d)$ for some $d>0$. This is the attainment dichotomy in \code{CompactMinimum.negative\_attainment}.

At a finite negative minimizing pair set $a=x-\psi_t(y)$, $b=y-\psi_t(x)$, $A=F_t(a)$ and $B=F_t(b)$, where $F_t$ is the continuous cdf of $U_t$. First-order conditions give
\[
 A=F_t(x)(1-B),\qquad B=F_t(y)(1-A).
\]
Define the signed kernel
\[
 J(z)=\mathbf1_{z<b}+(1-B)\mathbf1_{z<x}
       -\mathbf1_{z<a}-(1-A)\mathbf1_{z<y}.
\]
We have $a\le x\le y$, $a<b\le y$, and $B\ge A$. Inspection gives $J\ge0$ on $(a,b)$ and $J\le0$ outside $[a,b]$. The stationarity identities give $\E J(U_t)=0$. Using $\psi_t(s)=sF_t(s)-\E[U_t\mathbf1_{U_t<s}]$ in the gap gives $\E[U_tJ(U_t)]=-D_t(x,y)$. Differentiation under the expectation (dominated by $|V|$, using atomlessness) gives
\[
 \partial_t D_t(x,y)=-\E[VJ(U_t)].
\]
Let $\ell$ be the affine secant of $g_t$ joining $a$ and $b$, of slope $s\le C$. Convexity gives $g_t\le\ell$ inside and $g_t\ge\ell$ outside, so
\[
 \E[VJ(U_t)]\le\E[\ell(U_t)J(U_t)]
 =-sD_t(x,y).
\]
Consequently, at a negative minimizing pair, $\partial_tD_t\ge sM(t)\ge CM(t)$.

If the infimum is attained instead by $K_t(d)$ at $d>0$, stationarity in $d$ gives $F_t(m_t-d)+F_t(m_t+d)=1$. With $a=m_t-d$, $b=m_t+d$, $A=F_t(a)$ and $B=F_t(b)$, use
\[
 J_\infty(z)=\mathbf1_{z<b}-\mathbf1_{z<a}-(B-A).
\]
It has zero mean, the same sign pattern, and $\E[U_tJ_\infty(U_t)]=-K_t(d)$. Differentiating $m_t$ as well as the stop-loss functions gives $\partial_t K_t(d)=-\E[VJ_\infty(U_t)]$. The same secant comparison yields the derivative bound $\partial_t K_t(d)\ge CM(t)$.

It is not necessary to differentiate the infimum itself. If $M(0)=0$ but $M(t_1)<0$ for some $t_1<1$, choose $\epsilon>0$ small enough that $e^{-Ct_1}M(t_1)+\epsilon t_1<0$. The continuous function $e^{-Ct}M(t)+\epsilon t$ attains a negative minimum at some $t_*>0$ on $[0,t_1]$. At $t_*$ choose the finite-pair gap or the infinite-limit gap attaining $M(t_*)$. After multiplying by $e^{-Ct}$ and adding $\epsilon t$, this is a differentiable upper contact function and has a relative minimum from the left at $t_*$. Its derivative is at most zero, but the proved bound makes it at least $\epsilon$, a contradiction. Thus $M(t)=0$ throughout. Passing to $t=1$ uses continuity of the stop-loss functions.

For general finite convex $h$, let $h_n$ agree with $h$ on $(-\infty,n]$ and extend it linearly to the right using its left slope at $n$. Each $h_n$ is nondecreasing, convex and globally Lipschitz. A supporting line at zero and monotonicity give $h_n(z)\ge h(0)-s_0|z|$ with $s_0\ge0$ independent of $n$. Thus for fixed $u$, $\pos{u-h_n(Z)}$ is dominated by $|u|+|h(0)|+s_0|Z|$ and converges pointwise to $\pos{u-h(Z)}$. Dominated convergence and the common $1$-Lipschitz bound pass the gap inequality to $h(Z)$, even if $\E h(Z)^+=\infty$.
\end{proof}
This proof is formalized by the modules \code{CompactMinimum}, \code{ConvexKernel}, \code{PathDerivative}, \code{KernelPullback}, \code{Envelope}, and \code{ConvexFlow}, together with \code{ConvexClosure}, \code{ConvexTruncate}, and \code{ConvexClosureExtended}. In particular, the latter supplies the negative-tail integrability bound for the image.

Since $W_k=(W_{\kstar})^{\kstar/k}$ for $0<k\le\kstar$, the required transformation is $h(z)=(z_+)^{\kstar/k}$, finite, nondecreasing and convex on $\R$. Theorem~\ref{thm:closure} reduces sufficiency to $\mathcal P(W_{\kstar})$. The Lean proof of \code{WeibullClassification.}\allowbreak\code{downward} uses the integrable-image case in \code{ConvexClosureFull.}\allowbreak\code{convex\_closure}.

\section{Analytic reduction at the endpoint}
\label{sec:reduction}
For this section let $k$ be in the certified bracket and assume $m(k)=1$. Write $F=F_k$, $\psi=\psi_k$, $K=K_1$. We use $3.4\le k\le3.5$, positive support, and $\psi'=F$.

\subsection{Support and the infinite-location limit}
If $\psi(x-\psi(y))=0$, the definition of $D$ and the Lipschitz bound on $\psi$ imply $D\ge0$. In particular this holds if $x\le0$ or $y-x\ge1$ (use $\psi(y)\ge y-1$). It remains to consider $x>0$ and $0\le d=y-x\le1$.

\begin{lemma}\label{lem:K}
$K(d)\ge0$ for all $d\ge0$.
\end{lemma}
\begin{proof}
Let $f=F'$ on the positive half-line and $g(d)=F(1+d)+F(1-d)-1=K'(d)$. For $0<d<1$ let
\[
 R(d)=\log\frac{f(1+d)}{f(1-d)}
 =(k-1)\log\frac{1+d}{1-d}-\lambda((1+d)^k-(1-d)^k).
\]
Then
\[
 \frac{R''(d)}d=\frac{4(k-1)}{(1-d^2)^2}
 -\lambda k(k-1)\frac{(1+d)^{k-2}-(1-d)^{k-2}}d.
\]
For $p=k-2\in[1,2]$, the function $G(d)=(1+d)^p-(1-d)^p$ is concave on $[0,1]$ and $G(0)=0$, hence $G(d)/d$ is nonincreasing. Thus $R''(d)/d$ is nondecreasing. This implies the negative set of $R$ is an interval: $R$ is concave then convex (allowing empty phases), and $R(0)=0$. On the concave phase a negative value cannot become positive later within that phase, and on the convex phase the strict sublevel set is an interval. The phases join continuously. Consequently the sign of $R$ has the pattern nonnegative, nonpositive, nonnegative, allowing empty intervals. Since $g'(d)=f(1+d)-f(1-d)$, $g$ is correspondingly nondecreasing, then nonincreasing, then nondecreasing. Now $g(0)=0$, $g(1)<0$, and $g(d)<0$ for $d\ge1$; it follows that $g$ is nonnegative up to a crossing and nonpositive thereafter. With $K(0)=0$ and $K(d)=H(1+d)\to0$ for $d\ge1$, integration gives $K\ge0$.
\end{proof}

\subsection{Eliminating large locations}
\begin{lemma}\label{lem:tail}
For $x\ge27/20$ and $0\le d\le1$, $D(x,x+d)\ge0$.
\end{lemma}
\begin{proof}
Set $a=x-\psi(x+d)$ and $b=x+d-\psi(x)$. We have $a\le b$, $b-a\le2d$, and $b\le1+d$. By monotonicity of increments of $t^k$ on $t\ge0$,
\[
 (b_+)^k-(a_+)^k\le(1+d)^k-(1-d)^k.
\]
For $c=27/20$, $p=k-1\ge12/5$, we have $c^p\ge2$. The vector
$((1+d)/(c+d),(1-d)/(c+d))$ is a convex combination of $(1/c,1/c)$ and $(2/(c+1),0)$, with weights $c(1-d)/(c+d)$ and $(c+1)d/(c+d)$. Each vector has sum of $p$th powers at most one, so convexity gives
\[
 (1+d)^p+(1-d)^p\le(c+d)^p\le(x+d)^p.
\]
Integrating the power derivative from $0$ to $d$ proves $(1+d)^k-(1-d)^k\le(x+d)^k-x^k$. Differentiating $D(x,x+d)$ in $x$ with fixed spacing yields
\[
 (1-F(x+d))(1-F(a))-(1-F(x))(1-F(b))\le0,
\]
where the inequality follows by the exponent comparison for Weibull survival probabilities. Hence the gap is nonincreasing with limit $K(d)$, which is nonnegative by Lemma~\ref{lem:K}.
\end{proof}

\subsection{Eliminating very small locations}
\begin{lemma}\label{lem:small}
For $0<x\le1/10$ and $x\le y$, $D(x,y)\ge0$.
\end{lemma}
\begin{proof}
The density $f(t)=\lambda k t^{k-1}e^{-\lambda t^k}$ is increasing on $(0,1]$ for $k\in[3.4,3.5]$, since $k-1\ge\lambda k$. Also $tf(t)\le kF(t)$, by $e^z\ge1+z$. From $1-e^{-z}\le z$ and the matching lower bound $1-e^{-z}\ge .999z$ for $z=\lambda t^k$, $0\le t\le0.1$, we have
\[
 .999\,\frac{\lambda t^{k+1}}{k+1}\le\psi(t)\le\frac{\lambda t^{k+1}}{k+1},\qquad
 \psi(t)\le\frac{tF(t)}{.999(k+1)}.
\]
The upper power bound holds for all $t\ge0$. We also have $\psi(1)>.1$: using the quadratic lower bound $1-e^{-z}\ge z-z^2/2$ in the integral gives $\psi(1)\ge\lambda/(k+1)-\lambda^2/(2(2k+1))>.1$ for the stated range, using $.69<\lambda<.70$.

If $\psi(y)\ge x$, the support shortcut applies. Otherwise $y<1$. Put $v=\psi(x)$, $u=\psi(y)$. If $u\ge.16x$, then $\psi(x-u)\le\psi(x)/2$ since $x-u\le.84x$ and $.84^{k+1}/.999\le1/2$. The remaining loss $\psi(y)-\psi(y-v)\le F(y)v\le v/2$ proves the gap inequality.

In the remaining case, at every $s\in[x,y]$ write $u_s=\psi(s)\le.16x$. By monotonicity of the density on $[0,1]$ and the bounds above,
\[
 F(x-u_s)\ge F(x)(1-ku_s/x),\quad
 F(s)-F(s-v)\le F(x)F(s)\frac{k}{.999(1+k)}\frac{x}{s}.
\]
The coefficient $k/(.999(1+k))$ is at most $.779$. If $s\le2x$, the power upper bound gives $u_s\le.006x$, so
$k u_s/x+.779 x/s\le3.5(.006)+.779<1$.
If $s>2x$, the corresponding bound is $3.5(.16)+.779/2<1$. Therefore
\[
 \partial_s D(x,s)=F(s)F(x-\psi(s))-[F(s)-F(s-v)]\ge0.
\]
Integrate from $s=x$, where the gap vanishes.
\end{proof}

The support shortcut and Lemmas~\ref{lem:K}--\ref{lem:small} reduce the endpoint to the compact region
\begin{equation}\label{eq:compact}
 .1\le x\le1.35,\qquad x\le y\le x+1.
\end{equation}
This reduction is formalized in \code{RemainingCompact.endpoint\_iff\_compact}, with rational analytical cutoffs $0.1$, $1.35$, and $1$.

\section{Certification of the compact region}
\label{sec:cert}
The remaining proof is a finite, exact certificate. The following criteria explain how each accepted rectangle certifies all of its real points satisfying \eqref{eq:compact}.

\subsection{A stop-loss ratio inequality}
For $t>0$,
\[
 \frac{f(t)}{F(t)}=\frac{k}{t}\frac{\lambda t^k}{e^{\lambda t^k}-1}
\]
is decreasing, since each positive factor is nonincreasing. Integrating $f(t)F(s)\le F(t)f(s)$ over $0<s<t$ gives $f(t)\psi(t)\le F(t)^2$, so $(\log\psi)'=F/\psi$ is nonincreasing. For each $u\ge0$ it follows that
\[
 x\longmapsto\frac{\psi(x-u)}{\psi(x)}\quad(x>0)
\]
is nondecreasing (it vanishes for $x\le u$). Also the increment $\psi(y)-\psi(y-v)$ is nondecreasing in $y$ for $v\ge0$; its ratio to $v>0$, with right endpoint fixed, is nonincreasing in $v$. These facts, formalized in \code{RatioMonotone}, are used in the first acceptance criterion.

\subsection{Two continuous acceptance criteria}
Let $[a,b]\times[c,d]$ be a rational box, $Y=\min(b+1,d)$ and $y_m=\max(a,c)$. All subsequent inequalities are required for the actual shape satisfying the root equation and bracket.
\begin{proposition}[Direct acceptance]\label{prop:direct}
Suppose $v_l>0$, $u_l\ge0$, $C_L>0$ and
\[
\begin{array}{lll}
 v_l\le\psi(a),&u_l\le\psi(y_m),&\psi(Y)\le P_U,\\
 P_L\le\psi(Y-v_l),&C_L\le\psi(b),&\psi(b-u_l)\le B_U.
\end{array}
\]
If $B_U/C_L\le 1-(P_U-P_L)/v_l$, then $D(x,y)\ge0$ throughout the box restricted to \eqref{eq:compact}.
\end{proposition}
\begin{proof}
Write $v=\psi(x)>0$, $u=\psi(y)$. The increment/ratio monotonicities give
\[
 \frac{\psi(y)-\psi(y-v)}v\le\frac{\psi(Y)-\psi(Y-v_l)}{v_l},\qquad
 \frac{\psi(x-u)}v\le\frac{\psi(b-u_l)}{\psi(b)}.
\]
Subtract these two upper bounds from one to bound $D(x,y)/v$ below. The certificates and the assumed scalar inequality give the result.
\end{proof}

\begin{proposition}[Derivative acceptance]\label{prop:deriv}
Suppose $v_b\ge\psi(b)$, $u_h\ge\psi(Y)$, $0\le f_a\le F(a)$, $0\le f_h\le F(a-u_h)$, and
\[
 e_h\ge\exp\{\lambda[Y^k-(Y-v_b)_+^k]\}-1.
\]
If $(1-f_a)e_h\le f_af_h$, then the restricted box satisfies $D\ge0$.
\end{proposition}
\begin{proof}
For $x\le s\le y$, let $v=\psi(x)$, so
\[
 F(s)-F(s-v)=(1-F(s))\{\exp(\lambda[s^k-(s-v)_+^k])-1\}.
\]
The exponent increment increases with either $s$ or the nonnegative amount $v$ because $k\ge1$. Hence this difference is at most $(1-f_a)e_h$. At the same time $F(s)F(x-\psi(s))\ge f_af_h$. Thus the derivative in the second argument is nonnegative along the whole segment $[x,y]$, not just at $y$. Integrate from the diagonal.
\end{proof}

Boxes entirely outside the domain, or whose stop-loss argument vanishes by the support shortcut, can be accepted without these tests. All these rules are formalized in \code{BoxCriteria} and \code{BoxVerification}.

\subsection{Rational enclosures and finite verification}
For $t\ge0$ write $\psi_k(t)=t-\int_0^t\exp(-\lambda s^k)\,ds$. The enclosure for the integral uses the odd/even Taylor polynomials \eqref{eq:taylor}, with directed rational bounds for $\lambda t^k$, exponentials and real powers. The underlying log/exp bounds are finite Taylor sums with proven remainders; for example for $0\le z<1$,
\[
 \left|-\log(1-z)-\sum_{j=1}^n z^j/j\right|
 \le \frac{z^{n+1}}{1-z}.
\]
Even-degree Taylor truncation of $e^{-u}$ is an upper bound and odd-degree is a lower bound for $u\ge0$, by the integral remainder with known sign. Real powers of positive rationals are enclosed via $t^k=\exp(k\log t)$. For $t\le1$, $F_k(t)$ and $\psi_k(t)$ are nonincreasing in $k$; for $t\ge1$, $F_k(t)$ is nondecreasing in $k$. For $k_l\le k\le k_u$ and $t\ge1$, splitting the integral at one yields the bounds
\[
\psi_{k_u}(1)+\psi_{k_l}(t)-\psi_{k_l}(1)\le\psi_k(t)\le\psi_{k_l}(1)+\psi_{k_u}(t)-\psi_{k_u}(1).
\]
The mean equation is used separately for the root and far-spacing shortcuts. Thus all enclosures hold at the exact critical shape, not at a substituted decimal. The modules \code{SurvivalTaylor}, \code{NumericBounds}, \code{ShapeEnclosure}, and the integer interval and Horner-evaluation modules verify the analytic and rational arithmetic stages. For speed, convexity supplies upper secant and lower tangent bounds, reusing verified values. These one-sided interpolation rules are checked with exact rational arithmetic.

The root rectangle is $[1/10,27/20]\times[1/10,47/20]$. Repeated bisection of one coordinate yields a finite binary tree of closed rectangles. The certified collection consists of 15,045 leaves grouped into 110 shards. The lower/upper bound data and the acceptance margins are rational. A parent is verified using its two child theorems, with each split and the root geometry checked in Lean. This certifies the full continuous domain in \eqref{eq:compact}, including its boundaries and the diagonal.

\begin{center}
\begin{tabular}{lr}
\toprule
Certificate data & Count\\
\midrule
Direct criterion leaves & 13,340\\
Derivative criterion leaves & 1,613\\
Outside-domain leaves & 92\\
Total leaves & 15,045\\
Shard modules & 110\\
Direct numerical bound records & 8,995\\
Derived bound records & 33,869\\
\bottomrule
\end{tabular}
\end{center}
\paragraph{Example of a leaf.}
The first leaf of shard 000 is $[1/10,1049/10240]\times[1/10,1069/10240]$. Its derivative certificate uses the following exact finite decimal rationals, presented as multiples of powers of ten:
\[
\begin{array}{rl}
 v_b &= 6.3160682250184763\cdot10^{-6},\\
 u_h &= 6.8684326540508733\cdot10^{-6},\\
 f_a &= 2.519011415811780218\cdot10^{-4},\\
 f_h &= 2.518416442969354870\cdot10^{-4},\\
 e_h &= 6.07819483564686\cdot10^{-8}.
\end{array}
\]
The rational acceptance margin $f_a f_h-(1-f_a)e_h$ is greater than $2.6\cdot10^{-9}$. The declaration \code{Shard000.leaf000} (in file \code{NamedLeaves/}\allowbreak\code{Shard000.lean}) imports the bounding statements from the certified rule modules and decides the margin by exact kernel reduction. Each decimal entry in the witness table is parsed as an exact rational number rather than a floating-point value.

The table summarizes the frozen certificate data. The finite certificate is verified by the Lean declaration \code{FullNamedCertificate.node\_root}. The proof of that declaration imports all the shard results, and the shard results import exact bound proofs. Generation/search scripts are not relied on as mathematical oracles: only the validated inequalities and coverage enter the final theorem.

\begin{proof}[Completion of Theorem~\ref{thm:main}]
The compact-box root theorem together with Section~\ref{sec:reduction} establishes $\mathcal P(W_{\kstar})$. Apply Theorem~\ref{thm:closure} to every smaller positive shape. Section~\ref{sec:root} excludes every greater shape. Lemma~\ref{lem:pair} and the affine identity give the stated classification.
\end{proof}

\section{Extensions and limits}
\subsection{Welfare--profit weighted objectives}
For normalized Weibull costs with $z>0$ the virtual cost in the weighted framework of \cite[Appendix D]{MMR} is
\[
 h_\alpha(z)=z+\alpha\frac{F_k(z)}{f_k(z)}
 =z+\alpha\frac{e^{\lambda z^k}-1}{\lambda k z^{k-1}}.
\]
The correction extends continuously to zero and has the series
\[
 C_k(z)=\frac1k\sum_{j\ge0}\frac{\lambda^j z^{1+kj}}{(j+1)!},\qquad z\ge0.
\]
Each term is nonnegative, nondecreasing and convex; pointwise convergence follows from the exponential series. As in \code{WeibullVirtual.tr}, extend the entire virtual cost by zero on $z<0$. Then $h_\alpha(z)=z_++\alpha C_k(z_+)$ is finite, nondecreasing and convex on $\R$ for $\alpha\ge0$. Theorem~\ref{thm:closure} proves the optimality of ordering by nonincreasing value for $0<k\le\kstar$ and all such weights, even though positive virtual-cost means need not be finite.

More specifically, let $w(q)$ be the cost quantile for $0\le q<1$ and
\[
 C_\alpha(q)=(1-\alpha)\int_0^q w(s)\,ds+\alpha q w(q).
\]
For $0<q<1$ we have $C_\alpha'(q)=h_\alpha(w(q))$, a nondecreasing marginal cost. For any net value $z$ the optimized increment is
\[
 \sup_{0\le q<1}\{qz-C_\alpha(q)\}
 =\int_0^1\pos{z-h_\alpha(w(q))}\,dq
 =\E\pos{z-h_\alpha(W_k)}.
\]
Indeed the objective is the integral of $z-h_\alpha(w(s))$, with a nonnegative part up to a cutoff and a nonpositive part after it. Quantile pushforward gives the final equality. For $\alpha=0$, extending to $q=1$ by the finite limiting welfare cost cannot improve this supremum; for $\alpha>0$ the limiting cost is $+\infty$, so the endpoint is not a finite-cost choice. The maximum on $[0,1)$ is attained, possibly at $0$ (\code{WeibullWeightedOptimum.}\allowbreak\code{objective\_max}). The equality with the virtual stop-loss function is \code{WeightedBellman.}\allowbreak\code{conjugate\_eq}. The endpoint $q=1$ is treated by a left limit in the separate theorem \code{WeightedEndpoint.}\allowbreak\code{endpoint\_complete}. In the welfare--profit interpretation $\alpha\in[0,1]$; the mathematical virtual-cost representation extends to all $\alpha\ge0$.

\begin{remark}
The result for positive weights is sufficient, not a necessary-and-sufficient threshold claim.
\end{remark}
For each $k>\kstar$ the strict welfare counterexample persists under sufficiently small nonnegative weights. For fixed $t$ the difference between the original and virtual stop-loss functions is between zero and $\alpha C_k(t_+)$. Monotonicity and the Lipschitz property, applied to the two nested arguments of the gap, give
\[
 |D_\alpha(x,y)-D_0(x,y)|\le3\alpha(C_k(x_+)+C_k(y_+)).
\]
A small enough weight therefore preserves any strict negative gap. The theorem \code{failure\_}\allowbreak\code{small\_weight} in \code{FullNamedRobustness} gives failure of the virtual pair property for $0\le\alpha<\epsilon(k)$ with $\epsilon(k)>0$. We do not determine the exact threshold at a fixed positive weight.

\subsection{Mean exceeding median alone is insufficient}
The Weibull characterization should not be extrapolated to arbitrary log-concave laws. Consider the density on $[-1,1]$
\[
 f(t)=\frac35-\frac{17t}{8192}-\frac{3t^2}{10}
       +\frac{163t^3}{12288}-\frac{7t^5}{512},
\]
and take it to be zero outside. Its positivity and strict concavity on its support follow from elementary rational bounds: $f\ge3/5-3/10-17/8192-163/12288-7/512>0$, and
$f''=-3/5+(163/2048)t-(35/128)t^3<0$ there. Integration gives total mass $1$, mass $1/2$ on $[-1,0]$, and mean $1/61440$. Thus its median is zero and its mean is strictly larger. To evaluate the gap, let $P,Q$ be antiderivatives of $f$ and $tf$, respectively. On the support $\psi(t)=t(P(t)-P(-1))-(Q(t)-Q(-1))$; above the support $\psi(t)=t-1/61440$. Evaluating the exact rational expressions at $x=1$, $y=3/2$ gives
\[
 D(1,3/2)=
 -\frac{6732243004246221850804224007}
 {165245047968574625317650432000000}<0.
\]
The sign is certified in \code{PolynomialBoundary.pair\_failure}; shifting the cost by $1$ gives nonnegative costs on $[0,2]$ with mean $1+1/61440$ and median $1$, and the same negative gap at $x=2,y=5/2$ by the affine formula. The density is log-concave on its support (and as an extended nonnegative function on $\R$), illustrating explicitly that mean--median ordering is insufficient in general.

\section{Formal statement and reproducibility}
The formal object is a Bellman composition over an arbitrary finite list of real values, with $W_k$ represented as a measurable function of the standard exponential probability space. The primary results are:
\begin{center}
\small
\begin{tabular}{p{.40\textwidth}p{.53\textwidth}}
\toprule
Mathematical claim & Lean module and declaration\\
\midrule
Critical root uniqueness & \code{RootUnique.}\allowbreak\code{unique\_gamma\_crossing}\\
Exact pair classification & \code{FullNamedCertificate.exact\_classification}\\
Exact list classification & \code{FullNamedCertificate.}\\[-2pt]
& \code{exact\_global\_classification}\\
Positive affine changes & \code{FullNamedAffine.}\\[-2pt]
& \code{global\_affine\_classification}\\
Convex closure & \code{ConvexClosureExtended.}\\[-2pt]
& \code{convex\_closure\_extended\_global}\\
Weighted-model sufficient condition & \code{FullNamedWeighted.}\\[-2pt]
& \code{weighted\_global\_sufficient}\\
Small-weight counterexamples & \code{FullNamedRobustness.}\\[-2pt]
& \code{failure\_small\_weight}\\
Translated pair counterexample & \code{PolynomialTranslated.}\\[-2pt]
& \code{translated\_pair\_failure}\\
\bottomrule
\end{tabular}
\end{center}

\noindent\textbf{Public proof archive.}
The strict sources are available in \href{https://github.com/VitaElegy/weibull-lean4/blob/bb96fabf4f60c6889766b8eb4a1dc683e9a06ad1/Weibull-Lean4-strict-candidate.zip}{\code{Weibull-Lean4-strict-candidate.zip}} at commit \code{bb96fabf4f60c6889766b8eb4a1dc683e9a06ad1} of \code{VitaElegy/weibull-lean4}. The SHA-256 of this ZIP is
\begin{center}\small\ttfamily
fb12473f678579e5be3a89bb9dea8438fa0b4267fadbb8fd5246fed854f08d3d
\end{center}
\noindent All 1,248 Lean files in the public ZIP are byte-for-byte identical to the corresponding files in the larger frozen archive \code{weibull-stopping-FINAL-strict-lean.zip}, whose SHA-256 is
\begin{center}\small\ttfamily
18bc8c258cfd62a134daa184efc7d8cd5591b99996cafd33414eb5adb26973df
\end{center}
\noindent The public ZIP includes the certificate data and generated proofs. It supports checking the supplied sources. It omits the search and generation scripts, historical logs and native comparison modules. Regeneration of the proof sources from scratch has not been verified.

\medskip
\noindent\textbf{Verification.}
The strict proof uses Lean 4.19.0 and mathlib 4.19.0 at revision
\begin{center}\small\ttfamily
c44e0c8ee63ca166450922a373c7409c5d26b00b
\end{center}
\noindent An earlier independent build compiled all 1,248 local modules from source using the matching mathlib binary cache. The public package check recompiled the 11 roots and \code{VirtualRobustness}, reusing 1,236 local compiled modules whose hashes matched the earlier build records. Both checks reported only \code{propext}, \code{Classical.choice} and \code{Quot.sound} for the 30 distinct declarations audited at the roots. A separate import of ten representative results printed their types and transitive axiom dependencies.

\medskip
\noindent\textbf{Reproduction.}
Use Python 3, Lean and Lake on \code{PATH}, and a prepared checkout of the pinned mathlib revision with its dependencies and matching cache. From the extracted public ZIP, set \code{MATHLIB} to that checkout. For a fresh project build, start with an absent or empty \code{.reproduce-strict} directory.
\begingroup\small
\begin{verbatim}
MATHLIB=../mathlib4
shasum -a 256 -c SHA256SUMS.txt || exit 1
python3 -I -B -S reproduce.py --mathlib "$MATHLIB" --mode strict --jobs 1 --plan-only
python3 -I -B -S reproduce.py --mathlib "$MATHLIB" --mode strict --jobs 1
\end{verbatim}
\endgroup
\noindent The first Python command lists the dependency graph. The second builds the strict proof and writes \code{verification.json} and module logs in \code{.reproduce-strict}. For a separate check of rational arithmetic and coverage in the JSON data, run \mbox{\code{python3 -I -B -S check-hybrid-rational.py}}. Lean verifies the proof directly from the supplied sources.

The formalization covers the Bellman formulation and its mathematical extensions; Section 2 provides the bridge to the sequential offering model of \cite{MMR}.

\section{Concluding remarks}
The classification closes a particular open interval in the Weibull family, with a finite, checked endpoint certificate. The transformation theorem provides a structural explanation for why only the critical shape needs a certificate. Further work includes an entirely analytic proof at the critical endpoint, a characterization of the optimality boundary for fixed positive profit weights, and sufficient structural conditions beyond mean--median comparison.

\section*{Provenance and AI involvement}
The text of this contribution is primarily AI-generated, and some parts of this contribution, but not all, have been checked and understood by a human. Generative AI was used across problem exploration, mathematical proof development, interval-certificate construction, Lean formalization, verification workflows, and drafting. No AI system is listed as an author or contributor. Machine verification and literature checks do not substitute for independent human peer review.

\end{document}